\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Petz}{\mathcal{P}}
\newcommand{\relent}{\mathrm{D}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\title{Small conditional mutual information does not guarantee recovery by the ordinary Petz map}
\author{Aram W. Harrow (MIT)}
\hypersetup{pdftitle={Small conditional mutual information does not guarantee recovery by the ordinary Petz map}}

\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
We construct tripartite states for which conditional mutual information and the fidelity of ordinary, unrotated Petz recovery both tend to zero. The construction starts with a classical--quantum--classical state on \(2\times d\times 2\) dimensions whose Petz infidelity divided by its conditional mutual information grows at least linearly in \(d\). Tensor products amplify the infidelity while keeping the conditional mutual information small. We also determine the worst-case infidelity when the dimension of the untouched system \(A\) is at most \(m\). At small conditional mutual information tolerance \(\varepsilon\), the optimal order is \(\min\{1,\varepsilon\log(m/\varepsilon)\}\), with universal constants. The counterexamples use classical endpoint registers.
\end{abstract}

\paragraph{AI Process}
This paper is on Hexagon because the human contribution was simply to prompt ``If the quantum CMI is $\leq\epsilon$ then can we prove that the original Petz map is a good recovery map? I already know about the rotated Petz, etc,'', then ``Prove a dimension-free bound'' and finally ``Search for a counter-example to a universal linear infidelity bound.''  Then I asked it to contrast with Ibinson-Linden-Winter and Barnum-Knill, then check for more missing citations. Finally, I rewrote the AI disclosure because ChatGPT's original version (``ChatGPT assisted with mathematical exploration, numerical checks, and preparation of this manuscript.'') was misleading.  Enjoy!

\section{Introduction}

For a finite-dimensional tripartite state \(\rho_{ABC}\), write
\begin{equation}
 I(A:C\mid B)_\rho
 = S(\rho_{AB})+S(\rho_{BC})-S(\rho_B)-S(\rho_{ABC}),
 \qquad S(X)=-\Tr X\log X ,
 \label{eq:cmi}
\end{equation}
where logarithms are natural and \(0\log 0=0\). The ordinary Petz map on \(B\) is
\begin{equation}
 \Petz^\rho_{B\to BC}(X)
 =\rho_{BC}^{1/2}
   \bigl[(\rho_B^{-1/2}X\rho_B^{-1/2})\otimes I_C\bigr]
   \rho_{BC}^{1/2}.
 \label{eq:petz}
\end{equation}
Inverses are taken on the support. This map is trace preserving there and admits a channel extension to all of \(B\). Set \(\widehat\rho=(\id_A\otimes\Petz^\rho_{B\to BC})(\rho_{AB})\). We use squared fidelity \(F(X,Y)=\|\sqrt X\sqrt Y\|_1^2\) and write \(f(X,Y)=\sqrt{F(X,Y)}\) for root fidelity, also for positive subnormalized blocks.

Petz's equality theorem and the structure theorem for equality in strong subadditivity imply that \(I(A:C\mid B)_\rho=0\) exactly when \(\widehat\rho=\rho\) \cite{Petz1986,Petz1988,HJPW2004}. For positive CMI, Fawzi and Renner proved that some recovery channel achieves squared fidelity at least \(\exp(-I(A:C\mid B)_\rho)\) \cite{FawziRenner2015}. The same lower bound holds for the supremum over rotations of the Petz map \cite[Corollary~8]{Wilde2015}. An explicit average of rotated maps depending only on \(\rho_{BC}\) also achieves this guarantee \cite{SFR2016,STH2016,JRSWW2018}. Stronger bounds in terms of measured relative entropy hold for optimized recovery \cite{BHOS2015} and for an explicit average \cite{SBT2017}.

Can one simply use the ordinary map~\eqref{eq:petz}? The inequality \(I(A:C\mid B)_\rho\ge-\log F(\rho,\widehat\rho)\) arose from a R\'enyi monotonicity conjecture \cite{BSW2015,Wilde2017} and was posed explicitly in \cite[Eq.~(1.15)]{BLW2015}. Finite three-qubit counterexamples have since been reported \cite{Zoo2026,Zhang2026}. For general relative-entropy data processing, Seshadreesan, Berta, and Wilde proposed an analogous remainder \cite[Eq.~(6.24)]{SBW2015}, for which Bhattacharya gave a counterexample with a separately specified reference state \cite{Bhattacharya2026}. Positive estimates for the ordinary map involve additional divergence or spectral parameters \cite{CV2020,GaoWilde2021,Yang2026}.

A violation of the proposed inequality leaves open whether the error of ordinary recovery must at least tend to zero with the CMI, uniformly in dimension. We show that the error can instead approach its maximum, even when the recovery map is determined by the marginal of the very state being recovered.

\begin{theorem}\label{thm:no-go}
For every \(\varepsilon>0\) and \(0<\eta<1\), there is a finite-dimensional full-rank state \(\rho_{ABC}\), classical on \(A\) and \(C\), such that
\begin{equation}
 I(A:C\mid B)_\rho<\varepsilon,
 \qquad
 F(\rho_{ABC},\widehat\rho_{ABC})<\eta.
 \label{eq:no-go}
\end{equation}
\end{theorem}

Thus at every positive CMI tolerance the supremum of \(1-F(\rho,\widehat\rho)\) is one. The same holds for the trace distance \(\tfrac12\|\rho-\widehat\rho\|_1\) by the fidelity--trace distance inequalities \cite{FvdG1999}. In particular, the proposed bound \(I(A:C\mid B)_\rho\ge c\|\rho-\widehat\rho\|_1^2\) fails for every dimension-independent \(c>0\). Kim proposed such a bound with \(A\) and \(C\) interchanged \cite{Kim2013}, and Zhang proposed it for both directions \cite[Eq.~(3.2)]{Zhang2013}. Li and Winter review these conjectures in \cite[Eqs.~(13)--(16)]{LW2018}. The squared Bures distance \(2(1-f(\rho,\widehat\rho))\) tends to two in our examples, ruling out all five equivalent remainder inequalities of Berta, Lemm, and Wilde \cite[Theorem~5]{BLW2015}.

When the dimension of \(A\) is bounded, we determine the optimal rate at which the infidelity vanishes (Section~\ref{sec:bounded}). Section~\ref{sec:bk} explains the relation to the near-optimality of Petz recovery for entanglement fidelity.

\section{A single-copy construction}\label{sec:single}

The construction makes a rank-one perturbation of a diagonal matrix with geometrically spaced eigenvalues. Its expectation against a fixed vector is small after applying the logarithm, yet the same vector has constant loss of overlap under the ordinary Petz map. A rare classical flag makes the perturbed pair compatible with the marginal required in \eqref{eq:petz}.

\begin{proposition}\label{prop:single}
Let \(d\ge 2\) and let
\[
 \lambda_j=\frac{256^{-j}}{\sum_{i=0}^{d-1}256^{-i}}
 \quad(0\le j<d),\qquad q_d=\frac{\lambda_{d-1}}{4d}.
\]
For each \(0<q\le q_d\) there is an explicit state \(\omega(q)\) on \(2\times d\times 2\) dimensions, classical on \(A\) and \(C\), with
\begin{equation}
 I(A:C\mid B)_{\omega(q)}\le \frac{3q}{d},
 \qquad
 f(\omega(q),\widehat{\omega(q)})\le 1-\kappa q,
 \qquad \kappa=1-2^{-1/2}.
 \label{eq:single}
\end{equation}
Consequently, the ratio of squared-fidelity infidelity to CMI is at least \(\kappa d/3\).
\end{proposition}

\begin{proof}
On \(B\), take \(D=\operatorname{diag}(\lambda_j)\) and \(p=1/d\), and define
\[
 \ket u=d^{-1/2}\sum_j\ket j,\qquad
 \ket v=\sum_j\sqrt{\lambda_j}\ket j,\qquad
 P=\ket u\bra u,\quad V=\ket v\bra v.
\]
Let \(M=D+pV\) and set
\[
 \sigma_{BC}=\frac{D\otimes\ket0\bra0_C+pV\otimes\ket1\bra1_C}{1+p},
 \qquad \tau_{BC}=P\otimes\ket0\bra0_C .
\]
The tripartite state is
\begin{equation}
 \omega(q)_{ABC}
 =\ket0\bra0_A\otimes(\sigma-q\tau)
  +\ket1\bra1_A\otimes q\tau .
 \label{eq:state}
\end{equation}
It is positive because \(q<\lambda_{\min}(D)/(1+p)\), and its \(BC\) marginal is exactly \(\sigma\).

\paragraph{Ordinary recovery.}
The \(C=0\) block of \(\Petz^\omega(P)\) is \(KPK^\dagger\), with \(K=D^{1/2}M^{-1/2}\). Since \(\ket v=\sqrt d\,D^{1/2}\ket u\),
\begin{equation}
 KK^\dagger=(I+pdP)^{-1},
 \qquad |\bra u K\ket u|^2\le \bra u KK^\dagger\ket u=\frac{1}{1+pd}=\frac12.
 \label{eq:overlap}
\end{equation}
The root fidelity on the normalized \(A=1\) branch is \(|\bra u K\ket u|\), by the pure-state fidelity formula applied to \(\tau\). Root fidelity adds over the \(A\) blocks. The two \(A=0\) blocks each have trace \(1-q\), so their contribution is at most \(1-q\). This proves the fidelity bound in \eqref{eq:single}.

\paragraph{The logarithm estimate.}
Write \(\delta=\bra u(\log M-\log D)\ket u\). The integral for the matrix logarithm and the rank-one inverse formula give
\begin{align}
 \delta
 &=p\int_0^\infty
   \frac{|\bra u(D+sI)^{-1}\ket v|^2}
        {1+p\bra v(D+sI)^{-1}\ket v}\,ds \nonumber\\
 &\le \frac{p}{d}\sum_{i,j=0}^{d-1}
       \int_0^\infty
       \frac{\sqrt{\lambda_i\lambda_j}}{(\lambda_i+s)(\lambda_j+s)}\,ds .
 \label{eq:resolvent}
\end{align}
The integral is one for \(i=j\). For \(k=|i-j|>0\), partial fractions give \(k\log(256)\,16^{-k}/(1-256^{-k})\). Summing over separations yields
\begin{equation}
 \delta
 \le p\left[1+2\log(256)\frac{256}{255}\sum_{k\ge 1}\frac{k}{16^k}\right]
 =p\left[1+2\log(256)\frac{256}{255}\frac{16}{225}\right]<2p .
 \label{eq:logbound}
\end{equation}

\paragraph{Conditional mutual information.}
Set \(X=D/(1+p)\) and \(Y=M/(1+p)\). Evaluating \eqref{eq:cmi} on the classical blocks gives
\begin{align}
 I(A:C\mid B)_{\omega(q)}
 &=S(Y-qP)-S(Y)+S(X)-S(X-qP)\nonumber\\
 &=\int_0^q\bra u\bigl[\log(Y-tP)-\log(X-tP)\bigr]\ket u\,dt .
 \label{eq:derivative}
\end{align}
The trace derivative is valid since both matrices inside the logarithms are positive definite. Put \(b=\lambda_{\min}(X)\). For \(0\le t\le q\), \(Y-tP\le Y\) and \(X-tP\ge (1-t/b)X\). Operator monotonicity of the logarithm bounds the integrand by
\[
 \delta-\log(1-t/b)\le \frac2d+\frac{1+p}{2d}<\frac3d ,
\]
using \(t/b\le (1+p)/(4d)\le 1/2\) and \(-\log(1-x)\le 2x\) on that interval. Finally, \(1-F\ge 1-f\), and the CMI is positive since the computed fidelity is strictly less than one and Petz recovery is exact at zero CMI.
\end{proof}

Table~\ref{tab:numerics} gives numerical values for \(q=q_d\). The entropies and block fidelities were evaluated with 180-digit decimal arithmetic.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrr@{}}
\toprule
\(d\) & \(I(A:C\mid B)\) & \(1-F\) & \((1-F)/I(A:C\mid B)\)\\
\midrule
 2 & \(2.30046\times 10^{-4}\)  & \(2.93207\times 10^{-4}\)  & \(1.27456\)\\
 4 & \(1.00389\times 10^{-9}\)  & \(2.26283\times 10^{-9}\)  & \(2.25407\)\\
 8 & \(6.26268\times 10^{-20}\) & \(2.64630\times 10^{-19}\) & \(4.22551\)\\
16 & \(8.78328\times 10^{-40}\) & \(7.18240\times 10^{-39}\) & \(8.17735\)\\
\bottomrule
\end{tabular}
\caption{Conditional mutual information in nats and ordinary-Petz infidelity for \eqref{eq:state} at \(q=q_d\).}
\label{tab:numerics}
\end{table}

\section{Amplification by tensor products}

\begin{proof}[Proof of Theorem~\ref{thm:no-go}]
For the \(n\)-fold tensor power of a tripartite state, group all copies of each subsystem. CMI is additive, the Petz map in \eqref{eq:petz} factorizes, and fidelity is multiplicative. Apply these facts to \(\omega_d=\omega(q_d)\) with \(n_d=\lceil\sqrt d/q_d\rceil\). Equation~\eqref{eq:single} gives
\[
 I(A^{n_d}:C^{n_d}\mid B^{n_d})_{\omega_d^{\otimes n_d}}
 \le \frac{3}{\sqrt d}+\frac{3q_d}{d},
 \qquad
 F\!\left(\omega_d^{\otimes n_d},\widehat\omega_d^{\otimes n_d}\right)
 \le e^{-2\kappa\sqrt d}.
\]
Both bounds tend to zero. For sufficiently large \(d\), the desired inequalities are strict. A sufficiently small admixture of the maximally mixed state makes the tensor-power state full rank and preserves both inequalities by continuity. The conditioning marginal is already positive definite, so all operations in \eqref{eq:petz} are continuous at that state. The admixture preserves classicality on \(A^{n_d}\) and \(C^{n_d}\).
\end{proof}

More generally, tensor products convert any unbounded infidelity-to-CMI ratio into \eqref{eq:no-go}. If the one-copy infidelity is \(e>0\) and CMI is \(s\), then \(n=\lceil (\log(1/\eta)+1)/e\rceil\) copies have fidelity at most \(\exp(-ne)<\eta\) and CMI at most \((\log(1/\eta)+2)s/e\).

\paragraph{The two directions of recovery.}
Could small CMI at least force the two Petz reconstructions to be close to each other? Zhang \cite[Eq.~(3.3)]{Zhang2013} considered this weaker bound, as did Zhang and Wu \cite[Eq.~(3.6)]{ZW2014}. Suppressing identity factors, put
\[
 T=\rho_{AB}^{1/2}\rho_B^{-1/2}\rho_{BC}^{1/2},
 \qquad \widehat\rho=T^\dagger T,\qquad \check\rho=TT^\dagger .
\]
Here \(\check\rho\) recovers \(A\) from \(B\). The proposed lower bound on CMI is proportional to \(\|[T,T^\dagger]\|_1^2\). On the tensor powers above, the two reconstructions become almost perfectly distinguishable.

To see this, test one copy with \(\Pi=\ket1\bra1_A\otimes(I_B-P)\otimes I_C\). Its probability on \(\check\omega_d\) is zero because the \(A=1\) block of \((\omega_d)_{AB}\) is \(q_dP\), and its square root acts on both sides in \(\check\omega_d\). On \(\widehat\omega_d\), the event \(A=1\) has probability \(q_d\). Conditional on this event, the \(C=0\) block is \(KPK^\dagger\) and the \(C=1\) block is a nonnegative multiple of \(V\) of trace at most one. Hence the conditional probability of \(P\) on \(B\) is at most
\[
 |\bra u K\ket u|^2+|\langle u\mid v\rangle|^2
 \le \tfrac12+\frac{1}{d}\left(\sum_{j=0}^{d-1}16^{-j}\right)^2
 \le \tfrac12+\frac{(16/15)^2}{d}\le\tfrac34
 \qquad(d\ge5),
\]
by \eqref{eq:overlap} and the geometric spectrum. Thus \(\Pi\) succeeds with probability at least \(q_d/4\). Both reconstructions factorize, so testing each copy and accepting if any test succeeds gives, for \(T\) evaluated at \(\omega_d^{\otimes n_d}\),
\[
 \tfrac12\|[T,T^\dagger]\|_1\ge 1-(1-q_d/4)^{n_d}\longrightarrow 1
 \qquad\text{while}\qquad I(A^{n_d}:C^{n_d}\mid B^{n_d})\longrightarrow0 .
\]

\section{Optimal scaling at bounded \texorpdfstring{\(A\)}{A} dimension}\label{sec:bounded}

Define \(W_m(\varepsilon)\) as the supremum of \(1-F(\rho,\widehat\rho)\) over states with \(\dim A\le m\) and \(I(A:C\mid B)_\rho\le\varepsilon\). Systems \(B\) and \(C\) have arbitrary finite dimensions.

\begin{theorem}\label{thm:sharp}
There are universal constants \(a,b,\varepsilon_0>0\) such that, for all integers \(m\ge 2\) and \(0<\varepsilon\le\varepsilon_0\),
\[
 a\min\{1,\varepsilon\log(m/\varepsilon)\}
 \le W_m(\varepsilon)
 \le b\min\{1,\varepsilon\log(m/\varepsilon)\}.
\]
The lower bound holds already with \(A\) and \(C\) classical.
\end{theorem}

\paragraph{Upper bound.}
We adapt the resolvent argument for Petz recovery amplitudes from Gao and Wilde \cite[Sec.~4.2]{GaoWilde2021}. Keeping the Hilbert--Schmidt estimate for an amplitude gives a bound on squared-fidelity infidelity.

\begin{lemma}\label{lem:resolvent}
Let \(\mathcal N\) be a partial trace, and let \(\rho,\sigma\) be density operators with \(\rho\le c\sigma\), \(c\ge 1\). Put \(\rho'=\mathcal N(\rho)\), \(\sigma'=\mathcal N(\sigma)\) and \(s=\relent(\rho\|\sigma)-\relent(\rho'\|\sigma')\), where \(\relent(\rho\|\sigma)=\Tr\rho(\log\rho-\log\sigma)\). If \(0<s<1\), then
\begin{equation}
 1-F\bigl(\rho,\Petz_{\sigma,\mathcal N}(\rho')\bigr)
 \le \frac{s}{\pi^2}\left(8+\sqrt{\log(c/s^2)}\right)^2.
 \label{eq:dominated}
\end{equation}
Here \(\Petz_{\sigma,\mathcal N}\) is the ordinary Petz map with reference state \(\sigma\) and channel \(\mathcal N\).
\end{lemma}

\begin{proof}
First take \(\sigma>0\). On the Hilbert--Schmidt spaces define \(H(Z)=\rho Z\sigma^{-1}\) and \(H'(Z)=\rho' Z(\sigma')^{-1}\). The map
\[
 V(Z)=\mathcal N^\dagger\!\left(Z(\sigma')^{-1/2}\right)\sqrt\sigma
\]
is an isometry and satisfies \(V^\dagger HV=H'\), by multiplicativity of the adjoint of a partial trace and the trace adjoint identity. Write \(v=\sqrt{\sigma}\), \(v'=\sqrt{\sigma'}\), so \(Vv'=v\), and
\[
 w_t=(H+t)^{-1}v-V(H'+t)^{-1}v',\qquad t>0.
\]
Relative entropy is the expectation of \(H\log H\) in \(v\), with the analogous formula for the primed quantities. Inserting the integral
\(x\log x=\int_0^\infty [x/(1+t)-x/(x+t)]\,dt\) and using \(V^\dagger HV=H'\) gives
\begin{equation}
 s=\int_0^\infty t\bigl\|(H+t)^{1/2}w_t\bigr\|_2^2\,dt
 \ \ge\int_0^\infty t^2\|w_t\|_2^2\,dt.
 \label{eq:energy}
\end{equation}
Here \(\|\cdot\|_2\) is the Hilbert--Schmidt norm. Expanding the squared norm gives the difference of the two resolvent expectations in \(v\) and \(v'\).

The integral for the square root and \(H^{1/2}v=\sqrt{\rho}\) give
\[
 \|\sqrt{\rho}-V\sqrt{\rho'}\|_2
 \le \pi^{-1}\int_0^\infty \sqrt t\,\|w_t\|_2\,dt .
\]
At small \(t\), use \(\|w_t\|_2\le 2/t\). At large \(t\), expand the resolvents around \(1/t\). The leading terms cancel and
\(\|w_t\|_2\le(\|Hv\|_2+\|H'v'\|_2)/t^2\le 2\sqrt c/t^2\).
Indeed, \(\|Hv\|_2^2=\Tr\rho^2\sigma^{-1}\le c\) by \(\rho\le c\sigma\), and the same holds for the primed pair. Integrating over \((0,s)\) and \((c/s,\infty)\) gives \(4\sqrt s\) on each interval. Cauchy--Schwarz and \eqref{eq:energy} bound the middle integral by \(\sqrt{s\log(c/s^2)}\).

Put \(Z=V\sqrt{\rho'}\). Multiplicativity of \(\mathcal N^\dagger\) gives \(Z^\dagger Z=\Petz_{\sigma,\mathcal N}(\rho')\). The polar decomposition gives \(f(\rho,Z^\dagger Z)\ge\operatorname{Re}\Tr\sqrt{\rho}\,Z\), whence \(1-F(\rho,Z^\dagger Z)\le \|\sqrt{\rho}-Z\|_2^2\). This proves \eqref{eq:dominated}.

For singular \(\sigma\), mix each input with the same weight of the maximally mixed state and take the limit. The order bound is preserved. The relative entropies converge since each original first argument is supported on the support of the second, and the mixed states coincide outside that support. For the recovery limit, decompose the regularized primed input on \(\supp\sigma'\) and its complement. On the support the inverse converges. The positive recovered contribution from the complement tends to zero in trace norm because its input trace tends to zero and the regularized map is trace preserving.
\end{proof}

Now use \(\sigma=(I_A/d_A)\otimes\rho_{BC}\), \(d_A=\dim A\), and \(\mathcal N=\Tr_C\). The Petz map is \(\id_A\otimes\Petz^\rho\) on \(\rho_{AB}\), and \(s=I(A:C\mid B)_\rho\) by \eqref{eq:cmi}. Pinching on \(A\) bounds \(\rho\) by \(d_A\) times its block-diagonal part, and each diagonal block is at most \(\rho_{BC}\). Thus \(\rho\le d_A^2\sigma\). The lemma yields \(1-F=O(s\log(m/s))\) uniformly for \(d_A\le m\) and \(0<s\le 1/2\). At \(s=0\) the error is zero. Monotonicity of \(s\log(m/s)\) for these \(s\), together with \(1-F\le1\), proves the upper bound.

\paragraph{Lower bound.}
Take \(n=m-1\) copies of \(\omega(q)\). Process the classical register \(A^n\) by retaining one distinct label for each pattern with exactly one \(1\), and merging all other patterns into one label. The resulting \(A\) has \(m\) values. Its \(B^nC^n\) marginal, which determines its Petz map, is unchanged by this processing. CMI is at most \(3nq/d\), by additivity and monotonicity under local processing of \(A^n\). Each retained pattern has normalized root fidelity at most \(2^{-1/2}\), by \eqref{eq:overlap} and factorization across copies. The merged pattern contributes at most its probability. Consequently the infidelity is at least \(\kappa n q(1-q)^{n-1}\).

To choose the parameters, put \(x=n/\varepsilon\) and \(d=\lfloor\log(x)/(2\log256)\rfloor\). For \(\varepsilon\) below a universal constant, \(d\ge2\) and \(x\) is large enough that
\[
 \frac{\varepsilon d}{3n}=\frac{d}{3x}
 \le \frac{1-1/256}{4d\sqrt x}\le q_d .
\]
The first inequality holds for all sufficiently large \(x\) since \(d=O(\log x)\). The second follows from the geometric spectrum. Set \(q=\min\{\varepsilon d/(3n),1/(2n)\}\). The CMI is at most \(\varepsilon\), and Bernoulli's inequality gives \((1-q)^{n-1}\ge1/2\). The infidelity is therefore at least \(\tfrac{\kappa}{2}\min\{\varepsilon d/3,1/2\}\). Since \(d\) has order \(\log(m/\varepsilon)\) uniformly for \(m\ge2\), this proves the lower bound of Theorem~\ref{thm:sharp}.

\section{Comparison with distance to a quantum Markov chain}

Ibinson, Linden, and Winter \cite{ILW2008} study the minimum relative entropy from \(\rho_{ABC}\) to a state with zero CMI, allowing embeddings of the conditioning system. They show that this distance can exceed CMI by an unbounded factor. The ordinary Petz reconstruction can change the \(AB\) marginal and can have positive CMI, so the two recovery criteria are distinct.

The antisymmetric example makes the distinction particularly clear. Using the extension of Christandl, Schuch, and Winter \cite{CSW2012}, Erker \cite{Erker2015} exhibited states with vanishing CMI whose fidelity to every exact Markov state stays bounded away from one. Yet ordinary Petz recovery attains the Fawzi--Renner bound with equality on this family. Indeed, let \(\rho\) be the normalized projector onto \(\bigwedge^k\mathbb C^d\), with one particle each in \(A,C\) and the remaining \(k-2\) in \(B\). Every \(j\)-particle marginal is the normalized antisymmetric projector of rank \(r_j=\binom dj\), by unitary invariance and irreducibility. Each antisymmetric projector acts as the identity on the fully antisymmetric subspace. There \(\widehat\rho\) acts as the scalar \(r_{k-2}/r_{k-1}^2\) by \eqref{eq:petz}, so
\[
 F(\rho,\widehat\rho)=\frac{r_k r_{k-2}}{r_{k-1}^2}
 =\exp\bigl(-I(A:C\mid B)_\rho\bigr)\longrightarrow 1
 \qquad\text{for } k=\lceil(d+1)/2\rceil .
\]

For a second comparison, take the pure three-qubit family of \cite[Example~6]{ILW2008}. In a Hadamard basis on \(B\), it is
\[
 \ket\psi = v\ket{000}+\sqrt{uv}\bigl(\ket{011}+\ket{110}\bigr)+u\ket{101},
 \qquad u=x^2,\quad v=1-u,\quad r=u^2+v^2.
\]
The \(B\) marginal is diagonal with eigenvalues \(r,2uv\), and the \(BC\) marginal has two orthogonal unnormalized eigenvectors \(v\ket{00}+\sqrt{uv}\ket{11}\) and \(\sqrt{uv}\ket{10}+u\ket{01}\), of squared norms \(v,u\). For the pure target, \eqref{eq:petz} reduces the fidelity to the expectation of \(\rho_{AB}\otimes I_C\) in the unnormalized vector
\[
 \ket t=(I_A\otimes\rho_B^{-1/2}\otimes I_C)(I_A\otimes\rho_{BC}^{1/2})\ket\psi.
\]
Using the displayed \(BC\) blocks and the reflected \(AB\) blocks gives
\[
 F(\psi,\widehat\psi)
 = v\left(\frac{v^2}{\sqrt r}+\frac{u}{\sqrt2}\right)^2
   +u\left(\frac{u^2}{\sqrt r}+\frac{v}{\sqrt2}\right)^2.
\]
Thus \(1-F=(5/2-\sqrt2)u+O(u^2)\), while
\(I(A:C\mid B)_\psi=2h(u)-h(2uv)=2(\log 2)u+O(u^2\log(1/u))\), where \(h\) is binary entropy in nats. Its ordinary-Petz infidelity-to-CMI ratio has a finite limit, while the ratio for the distance to an exact quantum Markov state diverges.

\section{Comparison with the Barnum--Knill theorem}\label{sec:bk}

Barnum and Knill compare recovery channels by how well they preserve a purification of the input. To apply their theorem here, take the input to be \(\rho_{BC}\), the noise channel to be \(\Tr_C\), and the recovery channel to be \(\mathcal R:B\to BC\). Their reversal operation is exactly \(\Petz^\rho\) in \eqref{eq:petz}. To see what the comparison measures, let \(\Psi_{AZBC}\) be a purification of \(\rho_{ABC}\) and define
\begin{align*}
 G(\mathcal R)&=F\bigl(\rho_{ABC},(\id_A\otimes\mathcal R)(\rho_{AB})\bigr),\\
 E(\mathcal R)&=F\bigl(\Psi_{AZBC},(\id_{AZ}\otimes\mathcal R)(\Psi_{AZB})\bigr).
\end{align*}
Since \(AZ\) purifies \(BC\), \(E\) is the entanglement fidelity of \(\mathcal R\circ\Tr_C\) at \(\rho_{BC}\). Write \(G_*,E_*\) for the maxima of \(G,E\) over channels. Then \(G_*\) is the fidelity of recovery of Seshadreesan and Wilde \cite[Definition~1]{SW2015}. Barnum--Knill \cite[Theorem~3, Eq.~(13) of v2]{BK2002}, applied to the one-element ensemble \(\{(1,\rho_{BC})\}\), gives the first inequality in
\begin{equation}
 E_*^2\le E(\Petz^\rho)\le G(\Petz^\rho).
 \label{eq:bk}
\end{equation}
The second inequality follows from monotonicity of fidelity under tracing out \(Z\).

If \(\rho_{ABC}\) is pure, the extra register \(Z\) can be trivial. Then \(E(\mathcal R)=G(\mathcal R)\) for every channel, so \eqref{eq:bk} and Fawzi--Renner \cite{FawziRenner2015} give
\[
 F(\rho,\widehat\rho)\ge G_*^2\ge \exp\bigl(-2I(A:C\mid B)_\rho\bigr).
\]
Brand\~ao, Harrow, Oppenheim, and Strelchuk noted the pure-state bound and asked whether \(G(\Petz^\rho)\ge G_*^2\) extends to mixed states \cite[Discussion and Open Problems, following Eq.~(19)]{BHOS2015}.\footnote{The same discussion asks a separate question about replacing measured relative entropy by quantum relative entropy in the bound optimized over all recovery channels. H.~Fawzi and O.~Fawzi found numerical counterexamples to that proposal \cite[Eq.~(12)]{FF2018}.} Sutter, Fawzi, and Renner gave a classical counterexample \cite[arXiv, Eq.~(135) and Appendix~F]{SFR2016}.

For a classical distribution \(p\), \(\widehat p(a,b,c)=p(a,b)p(c\mid b)\), so \(\relent(p\|\widehat p)=I(A:C\mid B)_p\) and \(F(p,\widehat p)\ge e^{-I(A:C\mid B)_p}\). Thus a classical example cannot exhibit the separation in Theorem~\ref{thm:no-go}.

For mixed states, tracing out \(Z\) gives \(E_*\le G_*\), so a lower bound on \(G_*\) need not transfer to \(E_*\). For \(\rho=\omega_d^{\otimes n_d}\) in the proof of Theorem~\ref{thm:no-go}, Fawzi--Renner and \eqref{eq:bk} yield
\[
 G_*\ge \exp\!\left(-\frac{3}{\sqrt d}-\frac{3q_d}{d}\right)\longrightarrow 1,
 \qquad
 E_*\le\sqrt{G(\Petz^\rho)}\le e^{-\kappa\sqrt d}\longrightarrow 0.
\]
Thus even the best channel for preserving the purification has vanishing entanglement fidelity. Meanwhile \(G_*\to1\) and \(G(\Petz^\rho)\to0\). In particular, the mixed-state comparison fails with \emph{every} fixed positive power of \(G_*\) in place of \(G_*^2\), even along a sequence with vanishing CMI.

\paragraph{The role of the classical flag.}
The ensemble version of Barnum--Knill requires commuting input states and uses their average entanglement fidelity \cite[Eqs.~(9) and (13) of v2]{BK2002}. In \eqref{eq:state}, conditioning on the classical bit \(A\) gives \(\tau_0=(\sigma-q\tau)/(1-q)\) and \(\tau_1=\tau\). Their commutator is
\[
 [\tau_0,\tau_1]=\frac{[D,P]\otimes\ket0\bra0_C}{(1-q)(1+p)}\ne 0,
\]
since \(D\) has distinct diagonal entries and \(P\) projects onto the uniform vector. Moreover, for any classical flag with probabilities \(p_a\) and conditional states \(\tau_a\), block additivity of root fidelity gives
\[
 G(\mathcal R)=\left(\sum_a p_a\, f\bigl(\tau_a,\mathcal R(\Tr_C\tau_a)\bigr)\right)^2 .
\]
The ensemble criterion instead averages the fidelities of the individual branch purifications. Classicality of the flag alone supplies neither the commutation hypothesis nor equality of the two objectives.

\end{document}